\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{array,booktabs,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{19354F}
\definecolor{accent}{HTML}{006560}
\definecolor{trace}{HTML}{A34A21}
\definecolor{light}{HTML}{A9BBC5}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Deterministic Exact Matching via Short Augmenting Paths},
  pdfauthor={Yuya Ryuzaki},
  pdfsubject={Degree sums, random graphs, and the attainable red counts of perfect matchings},
  pdfkeywords={Exact Matching, perfect matching, augmenting paths, random graphs, matroid intersection}}

\setlist[enumerate]{leftmargin=1.95em,itemsep=2pt,topsep=4pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\spec}{\mathcal W}
\newcommand{\Aug}{\mathcal A}
\newcommand{\gains}{\mathcal S}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\mon}[1]{\langle #1\rangle}
\newcommand{\Nbar}{\overline N}
\newcommand{\refurl}[2]{\par\nobreak\noindent{\small\href{#1}{\nolinkurl{#2}}}}
\newcommand{\doi}[1]{\refurl{https://doi.org/#1}{doi:#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Sec}[1]{Section~\ref{#1}}
\newcommand{\App}[1]{Appendix~\ref{#1}}

\title{\bfseries\LARGE Deterministic Exact Matching\\[3pt] via Short Augmenting Paths}
\author{Yuya Ryuzaki}
\date{20 December 2026}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Use of AI.} OpenAI ChatGPT assisted with the preliminary research notes, the development and checking of the arguments, and the preparation of the English manuscript. Gemini Neon High was used to cross-check the arguments and suggest edits to the prose.}
\endgroup

\begin{abstract}
We give deterministic algorithms that find every attainable number of red
edges in a perfect matching, together with a witness for each number.
If every nonadjacent pair has degree sum at least \(n-c\), the running
time is \(n^{O(c+1)}\). Here \(n\) is the order of a general graph or
the size of either class of a balanced bipartite graph, where the condition
applies only across the classes.
For fixed \(0<\alpha\le 1\) and \(p\ge n^{-1+\alpha}\), a polynomial-time
test accepts \(G(n,p)\) and \(G(n,n,p)\) with high probability. On every
accepted graph the algorithm runs in \(n^{O(\alpha^{-4})}\) time for
every red--blue coloring.
The common ingredient is a bound on the length of augmenting paths after
a bounded number of vertex deletions. Short augmentations limit the change
in red count between successive perfect matchings. We fill the gaps with
vertex-disjoint even cycles or branch on a small set of vertices meeting
all short cycles of a given gain.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given a graph with red and blue edges, which integers occur as the number
of red edges in a perfect matching? Finding the two extremes is a
weighted matching problem. Even knowing both extremes can leave every
intermediate value in doubt. On a cycle of length \(2q\) whose edges
alternate in color, the only attainable counts are \(0\) and \(q\).
Adding a second disjoint cycle with the same coloring and length \(2s\)
gives the four possible sums \(0,q,s,q+s\), with repetitions if \(q=s\).
The freedom to make these two choices independently will be useful even
when the host graph is connected.

Let \(w(e)\) be \(1\) for red edges and \(0\) for blue edges.
For \(F\subseteq E(G)\) write \(w(F)=\sum_{e\in F}w(e)\).
The set of attainable counts is
\[
  \spec(G)=\{w(M): M\text{ is a perfect matching of }G\}.
\]
The \emph{Exact Matching} problem asks whether a given \(k\) belongs
to \(\spec(G)\). Throughout, computing \(\spec(G)\) includes returning
one perfect matching for each distinct value. We return the empty set
if no perfect matching exists, and \(\spec(\varnothing)=\{0\}\) for
the graph with no vertices.

\subsection{Main results}\label{sec:main}

All graphs are finite, simple and undirected unless explicitly stated
otherwise. We use two conventions throughout the paper. In the general
case \(n=|V(G)|\), and a nonedge is any pair of distinct nonadjacent
vertices. In the balanced bipartite case \(G=(X,Y;E)\), we use
\(n=|X|=|Y|\) and consider only nonedges in \(X\times Y\).
For graphs of odd order, \(\spec(G)=\varnothing\).

\begin{mainthm}[Degree sums]\label{thm:ore}
Let \(c\ge 0\) be an integer. If every nonedge \(xy\) of \(G\) satisfies
\begin{equation}\label{eq:ore}
                 \deg_G(x)+\deg_G(y)\ge n-c,
\end{equation}
then a deterministic algorithm computes \(\spec(G)\) in time
\(n^{O(c+1)}\).
\end{mainthm}

Minimum degree at least \(n/2-O(1)\) suffices for polynomial time.
The degree sum also allows a pendant vertex attached to a clique on
\(n-1\) vertices, since each nonedge has degree sum \(n-1\).
For fixed \(0<\eta<1\), relaxing the minimum degree to \(n/2-n^\eta\)
allows a polynomial reduction from unrestricted Exact Matching in
each model (\Sec{sec:padding}).

\begin{mainthm}[Random graphs]\label{thm:random}
Fix \(0<\alpha\le 1\). There is a deterministic polynomial-time test
of the uncolored graph with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On every graph that passes the test, a deterministic algorithm
computes \(\spec(G)\) in time \(n^{O(\alpha^{-4})}\) for any red--blue
coloring.
\item For every \(p=p(n)\ge n^{-1+\alpha}\), a graph drawn from
\(G(n,p)\) or \(G(n,n,p)\) passes with probability \(1-o(1)\).
\end{enumerate}
\end{mainthm}

Each possible edge is present independently with probability \(p\).
The test needs no knowledge of \(p\), and the coloring may depend on
the entire graph. Using exhaustive search on rejected graphs gives an
always-correct algorithm. The polynomial time bound holds with high
probability over the host graph. We derive no polynomial bound on
the expected running time.

\Thm{thm:core} gives the common algorithm, assuming short augmenting
paths exist after a bounded number of deletions. Without this promise,
\Thm{thm:cut} returns either the full set of counts in a balanced
bipartite graph or two vertex sets with no edges between them and a
bound on their combined size.

\subsection{Related work}\label{sec:prior}

Papadimitriou and Yannakakis~\cite{PY} posed Exact Matching in 1982.
Mulmuley, Vazirani and Vazirani~\cite{MVV} gave a randomized parallel
algorithm, placing the problem in \(\mathrm{RNC}\) and \(\mathrm{RP}\).
For unrestricted graphs, Goel~\cite{Goel} recently obtained a
deterministic \(2^{n^{o(1)}}\)-time algorithm using circuit lower bounds.
The deterministic polynomial-time question remains open in general.

El Maalouly and Steiner~\cite{ES} gave deterministic polynomial-time
algorithms for bounded independence number and, in bipartite graphs,
bounded bipartite independence number.
El Maalouly, Haslebacher and Wulf~\cite{EHW} developed a local search
method for graphs with a path-shortening property. Their results include
graphs whose complements exclude a fixed complete bipartite graph.
For \(G(n,p)\) they give a bound of
\(n^{O(p^{-12}\log^{12}n)}\) with correctness for all colorings and
targets with high probability. At \(p=1/2\) this is quasipolynomial.
\Thm{thm:random} gives polynomial time throughout the stated range
and an explicit test for the guarantee. The degree-sum bound allows both large independent sets and
large empty pairs. Join an independent set of size \(s\) to two
disjoint \(s\)-cliques. For even \(s\ge2\), the minimum degree is
\(2s-1\ge 3s/2\), yet the complement contains a \(K_{s,s}\).

Near-perfect matchings are used to traverse alternating cycles in
sampling algorithms~\cite{JS}. On feasible instances Yuster~\cite{Yuster}
achieves the prescribed red count with a matching at most one edge
short of maximum. Augmentation can change that count. We control the
change and compensate for it with disjoint cycles. Near the extrema we
use the edge-fixing theorems of El Maalouly, Haslebacher, Taubner and
Wulf~\cite{EHTW}. Our proofs are independent of the earlier approximation
scheme for bipartite Exact Matching optimization~\cite{Ryuzaki}.

\subsection{Proof outline}\label{sec:outline}

Start with a perfect matching of minimum weight and move toward one
of maximum weight, one alternating cycle at a time. Changing a whole cycle in one
step can skip many counts. Instead, traverse the cycle one edge at a
time, leaving at most two vertices exposed. Repair each intermediate
matching separately along a short augmenting path. The resulting
perfect matchings have bounded successive differences, even when the
repairs use vertices outside the cycle.

Two issues remain. First, some counts may be impossible for arithmetic
reasons. Every step is a union of short alternating cycles, so the
greatest common divisor of the positive changes available on short
even cycles gives a necessary congruence. Second, the sequence may skip
values even within this congruence class. We set aside disjoint cycles
before building the sequence. Choosing one of two matchings on each cycle realizes
enough consecutive terms of the progression to cover each jump.
If the greedy selection of cycles fails, the vertices already selected
meet every short cycle of some gain. Guessing how a solution covers
these vertices eliminates that gain and bounds the recursion depth.

The two applications use different features of the host graph.
Under~\eqref{eq:ore}, failure to augment in five edges forces a large
pair of sets with no edges between them. The degree sum then makes
the resulting subproblems almost complete. In the random models, a
spectral estimate lets us grow two disjoint alternating trees from any
exposed pair and join their last levels.

\section{From short augmenting paths to exact counts}\label{sec:core}

For an integer \(r\ge 1\), let
\begin{equation}\label{eq:parameters}
 L=2r,\qquad B=L^3,\qquad R=2(L+1)B,\qquad F=(r+1)B.
\end{equation}
Deleting \(t\) pairs means taking the induced graph after removing any
\(2t\) vertices in the general case, or \(t\) vertices of each class in
the bipartite case. No adjacency is required between deleted vertices.
A near-perfect matching leaves exactly two vertices exposed. An
augmenting path is a simple path between them whose edges alternate
outside and inside the matching. We measure its length in edges.

\begin{definition}[Short augmentations after deletions]\label{def:augment}
A graph \(G\) has property \(\Aug_r\) if, after deleting any \(t\) pairs
with \(0\le t\le R\), every near-perfect matching of the remaining graph
has an augmenting path of length at most \(2r-1\).
\end{definition}

\begin{mainthm}[Short augmenting paths]\label{thm:core}
Given \(r\ge 1\) and a graph \(G\) satisfying \(\Aug_r\), one can
compute \(\spec(G)\) deterministically in time \(n^{O(r^4)}\).
\end{mainthm}

Only \Lem{lem:congruence} below uses the promise for matchings the
algorithm may never see. All other uses are explicit searches, including
the two repairs in~\eqref{eq:extrema}. This distinction lets us remove
the promise in \Sec{sec:cut}.

\subsection{Moving between two perfect matchings}\label{sec:sequence}

\begin{lemma}\label{lem:sequence}
Suppose \(G\) satisfies \(\Aug_r\) and \(H\) is obtained by deleting
at most \(R\) pairs. For any perfect matchings \(M,N\) of \(H\), one
can construct in time \(n^{O(r)}\) a sequence of perfect matchings
\[
   M=Z_0,Z_1,\ldots,Z_s=N,\qquad
   s=O(n),\qquad |Z_{i+1}\setminus Z_i|\le L.
\]
\end{lemma}

\begin{proof}
First construct a sequence \(Q_0,\ldots,Q_s\) from \(M\) to \(N\)
that allows near-perfect matchings. Process the alternating cycles of
\(M\triangle N\) one at a time. On a cycle \(v_1,\ldots,v_{2a}\)
with current edges \(v_{2j-1}v_{2j}\), remove \(v_1v_2\).
For \(j=1,\ldots,a-1\), replace \(v_{2j+1}v_{2j+2}\) by
\(v_{2j}v_{2j+1}\). Finally insert \(v_{2a}v_1\).
Each step adds at most one edge and removes at most one edge.
The cycles are disjoint, so the total number of steps is \(O(n)\).

For each \(i\), independently set \(Z_i=Q_i\) if \(Q_i\) is perfect
and otherwise augment \(Q_i\) along a path of length at most \(2r-1\).
The path may leave the current cycle. We always resume the traversal
from \(Q_i\), so the repair has no effect on later steps. Each repair
adds at most \(r\) edges and removes at most \(r-1\). Thus
\[
 |Z_{i+1}\setminus Z_i|
 \le |Z_{i+1}\setminus Q_{i+1}|+|Q_{i+1}\setminus Q_i|
       +|Q_i\setminus Z_i|
 \le r+1+(r-1)=L.
\]
Enumerating vertex sequences suffices to find the paths within the
claimed time.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.91cm,y=1cm,>=Stealth]
\foreach \dx/\phase in {0/0,4.7/1,9.4/2}{
 \begin{scope}[shift={(\dx,0)}]
 \foreach \i in {0,...,3}{
   \coordinate (x\i) at (\i,.55);
   \coordinate (y\i) at (\i,-.55);
   \draw[light] (x\i)--(y\i);}
 \foreach \i/\j in {0/1,1/2,2/3}{\draw[light] (y\i)--(x\j);}
 \draw[light,rounded corners=4pt] (y3)--(3.27,-.85)--(-.3,-.85)--(-.3,.55)--(x0);
 \ifnum\phase=0
    \foreach \i in {0,...,3}{\draw[ink,line width=1.5pt] (x\i)--(y\i);}
    \node[font=\small] at (1.5,-1.21) {Initial matching};
 \fi
 \ifnum\phase=1
    \draw[accent,line width=1.5pt] (y0)--(x1);
    \draw[ink,line width=1.5pt] (x2)--(y2) (x3)--(y3);
    \node[font=\small] at (1.5,-1.21) {Two exposed vertices};
 \fi
 \ifnum\phase=2
    \foreach \i/\j in {0/1,1/2,2/3}{\draw[accent,line width=1.5pt] (y\i)--(x\j);}
    \draw[accent,line width=1.5pt,rounded corners=4pt]
                  (y3)--(3.27,-.85)--(-.3,-.85)--(-.3,.55)--(x0);
    \node[font=\small] at (1.5,-1.21) {Final matching};
 \fi
 \foreach \i in {0,...,3}{\fill[ink] (x\i) circle(1.9pt) (y\i) circle(1.9pt);}
 \ifnum\phase=1
    \foreach \v in {x0,y1}{\draw[trace,fill=white,line width=1.1pt] (\v) circle(3pt);}
 \fi
 \end{scope}}
\foreach \xx in {3.45,8.15}{\draw[->,ink,thick] (\xx,0)--++(.72,0);}
\end{tikzpicture}
\caption{Three stages of the traversal before repair. Thick edges form
the current matching. The open circles mark the vertices to be joined
by an augmenting path, which need not stay on this cycle.}
\label{fig:sequence}
\end{figure}

\subsection{A necessary congruence}\label{sec:gains}

Call a simple even cycle \emph{short} if it has at most \(2L\) edges.
Write \(C^-\) and \(C^+\) for its two alternating edge sets, ordered by
nondecreasing weight. Define
\[
 a(C)=w(C^+)-w(C^-),\qquad
 \gains(H)=\{a(C): C\text{ is short in }H,\ a(C)>0\}
          \subseteq\{1,\ldots,L\}.
\]
We consider all short cycles, independently of any current matching.
Consequently \(\gains(K)\subseteq\gains(H)\) for every subgraph \(K\) of
\(H\). We do not require either edge set on a cycle to extend to a
perfect matching of \(H\).

\begin{lemma}\label{lem:congruence}
Under the hypotheses of \Lem{lem:sequence}, let \(H\) have a perfect
matching. If \(\gains(H)=\varnothing\), all perfect matchings of \(H\)
have the same weight. Otherwise, all their weights are congruent
modulo \(g=\gcd\gains(H)\).
\end{lemma}

\begin{proof}
In the sequence of \Lem{lem:sequence}, each symmetric difference
\(Z_i\triangle Z_{i+1}\) is a disjoint union of even cycles with at
most \(2L\) edges in total. The change in weight is a signed sum of
their gains. Summing these changes proves both assertions.
\end{proof}

Consecutive weights differ by at most \(L\) in absolute value, since
the two matchings replace at most \(L\) edges of weight zero or one.
The sequence need not be monotone. We use only the divisibility in
\Lem{lem:congruence}, without identifying \(g\) with the greatest
common divisor of all attainable differences.

\subsection{Filling the gaps between successive counts}\label{sec:window}

Let \(S=\gains(H)\ne\varnothing\). Suppose that we have selected \(L\)
short cycles of each gain in \(S\), all vertex-disjoint, including
cycles with different gains. Write \(U\) for their union of vertices and
\(\beta\) for the sum of the weights \(w(C^-)\) over the selected cycles.
Then \(|U|=2t\) with \(t\le L\cdot |S|\cdot L\le B\).
In a bipartite graph, \(U\) contains \(t\) vertices of each class.

\begin{lemma}\label{lem:window}
Put \(d=\max S\), \(a_0=d(d-1)\) and \(g=\gcd S\).
For every multiple \(z\) of \(g\) in \([a_0,a_0+L]\), the selected
cycles have a perfect matching of weight \(\beta+z\).
The choices of alternating edge sets can be found constructively.
\end{lemma}

\begin{proof}
Work modulo \(d\), starting at \(0\) and adding elements of
\(S\setminus\{d\}\). The reachable residues form a subgroup, since an
additive inverse in a finite group can be obtained by repeated addition.
This subgroup consists of the \(d/g\) multiples of \(g\) modulo \(d\).
A shortest path to \(z\bmod d\) uses at most \(d/g-1\) additions.
The ordinary sum \(u\) of these additions is at most \(d(d-1)=a_0\).
In particular, \(z-u\) is a nonnegative multiple of \(d\).

Use \((z-u)/d\) further cycles of gain \(d\). The number needed is at most
\[
   d-1+\lfloor L/d\rfloor\le L,
\]
where the inequality follows from \((d-1)(L-d)\ge 0\).
The initial path also uses at most \(L\) copies of each gain.
Choose \(C^+\) for the cycles used and \(C^-\) for the rest. For \(d=1\)
the initial path is empty and the same argument applies.
\end{proof}

The lemma lets us combine a sequence of perfect matchings on \(H-U\)
with independent choices on \(U\). As a numerical example, take \(L=6\) and
\(S=\{4,6\}\). Then \(a_0=30\), and the cycles supply
\(30,32,34,36\) above \(\beta\). Even if the first step outside \(U\)
increases the weight by six, the two sets of four attainable values
share an endpoint.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.59cm,y=.60cm]
\foreach \row/\shiftx in {0/0,1/6,2/2,3/8}{
  \node[left,font=\small] at (-.7,-\row) {\(z_{\row}-z_0=\shiftx\)};
  \draw[accent!35,line width=2pt] (\shiftx,-\row)--++(6,0);
  \foreach \x in {0,2,4,6}{\fill[accent] (\shiftx+\x,-\row) circle(2.6pt);}
}
\foreach \x/\low/\high in {6/0/1,6/1/2,8/2/3}{
  \draw[trace,densely dashed,thick] (\x,-\low-.16)--(\x,-\high+.16);}
\foreach \x in {0,2,...,14}{\node[below,font=\footnotesize] at (\x,-3.3) {\(\x\)};}
\end{tikzpicture}
\caption{Weights relative to \(z_0+\beta+a_0\), where \(z_i\) is the
weight outside \(U\). Each row contains the four choices in the example.
Consecutive rows intersect even when the outside weight decreases.}
\label{fig:window}
\end{figure}

\subsection{The recursive algorithm}\label{sec:recursive}

A call works on the induced graph \(H\) left after fixing a matching
and deleting its endpoints. Its answer is measured in \(H\), with the
weight of the fixed edges added by the caller. Ordinary weighted
matching~\cite{Edmonds} detects infeasibility and gives perfect
matchings of minimum and maximum weights
\(\ell=\min\spec(H)\) and \(u=\max\spec(H)\).
The empty graph and graphs without perfect matchings are handled as in
\Sec{sec:intro}. Each time we record a weight, we retain a matching
that realizes it.

Enumerate the short cycles and compute \(S=\gains(H)\). If \(S\) is
empty, return \(\{\ell\}\) by \Lem{lem:congruence}. Otherwise, in
any fixed order of the gains, greedily select \(L\) cycles of each gain,
always avoiding the vertices of all previous selections.

\step{If a selection fails}
Suppose the failure occurs at gain \(a\). The union \(U\) of the vertices
used so far meets every short cycle of gain \(a\), and \(|U|\le 2B\).
Enumerate the matchings \(J\) covering \(U\) such that every edge of
\(J\) meets \(U\). Write \(V(J)\) for their endpoints. Return
\begin{equation}\label{eq:branches}
       \bigcup_J \bigl(w(J)+\spec(H-V(J))\bigr),
\end{equation}
computing the residual sets recursively. For any perfect matching \(T\),
its edges meeting \(U\) form one candidate \(J\). Every residual
witness in this branch extends by \(J\).

In every child, \(\gains(H-V(J))\subseteq S\setminus\{a\}\).
Thus there are at most \(L\) recursive steps on any branch, and each
deletes \(|J|\le 2B\) pairs. In particular, at the start of every call
the total number of deleted pairs is at most \(2LB\).

\step{If all selections succeed}
Put \(K=H-U\), with \(|U|=2t\) as in \Lem{lem:window}.
Before optimizing on \(K\), run the following repair procedure twice,
once from a perfect matching of weight \(\ell\) in \(H\) and once
from one of weight \(u\). The results certify that \(K\) has a perfect
matching and that its minimum and maximum weights satisfy
\begin{equation}\label{eq:extrema}
            \ell'\le \ell+rt,\qquad u'\ge u-(r+1)t .
\end{equation}
Restrict the chosen matching to \(K\). Only vertices matched to \(U\)
can be exposed. While \(2j>0\) vertices are exposed, keep two of them
(one per class in the bipartite case) and temporarily delete the rest.
Since \(j\le t\le B\), the total number of deleted pairs is at most
\[
        2LB+t+(j-1)\le 2LB+2B=R.
\]
Search this induced graph for an augmenting path of length at most
\(2r-1\). By \(\Aug_r\) the search succeeds. Augment and restore the
temporarily deleted vertices as exposed. Each step reduces \(j\) by one.

Starting at weight \(\ell\), at most \(t\) steps add at most \(rt\)
red edges, proving the first bound. Starting at weight \(u\), they add
at most \(rt\) blue edges. If a perfect matching of \(H\) has \(m_H\)
edges, then \((m_H-t)-u'\le m_H-u+rt\), proving the second bound.
Now compute the actual extrema on \(K\) by weighted matching.

Apply \Lem{lem:sequence} in \(K\) from a minimum to a maximum, and
write \(z_i=w(Z_i)\). The deletion count here is at most \(2LB+t\).
Put \(b_i=z_i+\beta+a_0\).
Since \(g\mid d\), we have \(g\mid a_0\), so \(b_i\) itself is attainable
in \(H\) and hence \(b_i\equiv\ell\pmod g\).
By \Lem{lem:window} every integer in
\([b_i,b_i+L]\) congruent to \(\ell\) modulo \(g\) is attainable.
Consecutive left endpoints differ by at most \(L\), so the larger of
them belongs to both progressions. Their union over the sequence
therefore covers every integer congruent to \(\ell\) modulo \(g\) in
\begin{equation}\label{eq:middle}
       [\,\ell'+\beta+a_0,\ u'+\beta+a_0+L\,].
\end{equation}
For each value, combine the corresponding \(Z_i\) with the chosen cycle matchings.

The choice \(z=a_0\) in \Lem{lem:window} gives a matching of \(t\) edges
of weight \(\beta+a_0\), so \(0\le\beta+a_0\le t\).
By~\eqref{eq:extrema}, the left endpoint of~\eqref{eq:middle} is at most
\(\ell+(r+1)t\le\ell+F\), and the right endpoint is at least \(u-F\).
\Lem{lem:congruence} excludes all other residue classes. It remains to
cover attainable values within distance \(F\) of either extreme.

\step{Recovering the two ends}
For integer weights, the \(j\)-th smallest distinct perfect matching
weight is the minimum among completions of some matching of at most
\(2(j-1)\) edges~\cite[Theorem~9]{EHTW}, or \(j-1\) edges in bipartite
graphs~\cite[Theorem~10]{EHTW}. Only inclusion constraints are needed.
Every attainable weight in \([\ell,\ell+F]\) has rank at most \(F+1\).
Enumerate all matchings of at most \(2F\) edges in \(H\). For each
extendible choice, minimize red and blue counts independently over
its completions. This recovers both ends even if they overlap, without
using \(\Aug_r\) again.

\begin{proof}[Proof of \Thm{thm:core}]
The bound on the deletion count justifies every use of \(\Aug_r\).
The successful selection case and the base cases give all attainable
weights with witnesses. Equation~\eqref{eq:branches} propagates this
guarantee by induction on \(|\gains(H)|\). The branching factor is
\(n^{O(B)}\), the depth is at most \(L\), and the work at each node
apart from recursive calls is \(n^{O(L+B+F)}\). There are only \(O(n)\)
distinct weights to store at any node. The total time is
\(n^{O(BL+F+L)}=n^{O(r^4)}\).
\end{proof}

\section{Graphs with a degree-sum bound}\label{sec:degree}

Assume~\eqref{eq:ore}. Set \(r=3\), so that \(L=6\), \(B=216\) and
\(R=3024\) in~\eqref{eq:parameters}. Put \(D=c+4R\).
We use the degree sum twice. It first turns a failed augmentation into
a large pair of sets with no edges between them. It then bounds the
number of missing edges per vertex inside the pieces that remain after
a small matching has been fixed.

\subsection{The obstruction to an augmentation of length at most five}

For vertex sets \(P,Q\), let \(E(P,Q)\) denote the set of edges with
one endpoint in \(P\) and the other in \(Q\). We look for nonempty
sets \(P,Q\) with
\begin{equation}\label{eq:pair}
          E(P,Q)=\varnothing,\qquad |P|+|Q|\ge n-D .
\end{equation}
In a bipartite graph we require \(P\subseteq X\), \(Q\subseteq Y\).
In a general graph we allow \(P\cap Q\ne\varnothing\), counting
the intersection twice in the sum.

\begin{lemma}\label{lem:five}
If no pair satisfies~\eqref{eq:pair}, then \(G\) has property \(\Aug_3\).
\end{lemma}

\begin{proof}
Delete at most \(R\) pairs, and let \(M\) be a matching of the remaining
graph \(H\) exposing only \(x,y\). An isolated vertex of \(H\) would
give~\eqref{eq:pair} together with all of \(V(H)\), or with the entire
opposite class of \(H\) in the bipartite case. Thus both exposed
vertices have neighbors. If \(xy\) is an edge, use it.

Otherwise every neighbor of \(x\) or \(y\) is matched. Denote the mate
map by \(M\), applied elementwise to sets, and take
\[
                  P=M(N_H(x)),\qquad Q=M(N_H(y)).
\]
In the bipartite case take \(x\in X\), so \(P\subseteq X\).
The mate map is injective on matched vertices. Since each exposed
vertex lost at most \(2R\) neighbors,
\[
    |P|+|Q|=\deg_H(x)+\deg_H(y)\ge n-c-4R=n-D.
\]
There is an edge \(uv\) with \(u\in P\) and \(v\in Q\), and it survives
in the induced graph \(H\). If \(uv\in M\), the path \(x,v,u,y\)
augments \(M\). Otherwise \(u\) and \(v\) belong to different matching
edges. Hence \(x,M(u),u,v,M(v),y\) is a simple augmenting path
of length five (Figure~\ref{fig:five}).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.86cm,y=1cm]
 \foreach \i/\lab in {0/x,1/{M(u)},2/u,3/v,4/{M(v)},5/y}{
   \coordinate (p\i) at (\i,0);
   \node[above=3pt] at (p\i) {\(\lab\)};}
 \draw[accent,dashed,line width=1pt] (p0)--(p1) (p2)--(p3) (p4)--(p5);
 \draw[line width=1.8pt,ink] (p1)--(p2) (p3)--(p4);
 \foreach \i in {1,...,4}{\fill[ink] (p\i) circle(2pt);}
 \foreach \i in {0,5}{\draw[trace,line width=1.2pt,fill=white] (p\i) circle(3pt);}
 \node[below=3pt,font=\small,accent] at (p2) {\(u\in P\)};
 \node[below=3pt,font=\small,accent] at (p3) {\(v\in Q\)};
\end{tikzpicture}
\caption{An augmenting path of length five. The two thick edges belong
to \(M\). The middle edge joins the mates of neighbors of \(x\) and \(y\).}
\label{fig:five}
\end{figure}

\step{Finding the sets}
If \(n\le 2D+4\), enumerate perfect matchings directly. In either
model there are at most \(n!\le n^n\le n^{2D+4}=n^{O(c+1)}\) candidates.
Otherwise any pair satisfying~\eqref{eq:pair} contains distinct
\(x\in P\) and \(y\in Q\). Write \(\Nbar(v)\) for the complement of
\(N_G(v)\) in \(V(G)\), including \(v\), or in the opposite class for
a bipartite graph. Then \(P\subseteq\Nbar(y)\), \(Q\subseteq\Nbar(x)\)
and
\[
 |\Nbar(y)\setminus P|+|\Nbar(x)\setminus Q|
 =2n-\deg_G(x)-\deg_G(y)-|P|-|Q|\le c+D .
\]
Enumerate ordered nonedges \(xy\) and remove a total of at most \(c+D\)
vertices from the two complements, counting the choices separately.
Testing the resulting pairs takes \(n^{O(c+1)}\) time. If no pair
qualifies, \Lem{lem:five} and \Thm{thm:core} finish the computation.

\subsection{Solving the pieces}\label{sec:pieces}

\begin{lemma}\label{lem:dense}
Suppose that in a general graph every vertex has at most \(h\)
nonneighbors other than itself, or that in a balanced bipartite
graph every vertex of one specified class has at most \(h\)
nonneighbors in the opposite class. Then \(\spec(G)\) can be computed
deterministically in time \(n^{O(h+1)}\).
\end{lemma}

\begin{proof}
Keep the constant \(R\) for \(r=3\). For \(n\le64(h+R+1)\) enumerate
all perfect matchings. In a larger bipartite graph there are at most
\(nh\) missing edges, so at most \(4h\) vertices in the opposite class
have degree below \(3n/4\). Enumerate all choices of matching edges
covering those vertices, each chosen edge incident to such a vertex,
and delete their endpoints. In a general graph no preliminary choice
is needed.

After any further deletion of at most \(R\) pairs, every remaining
degree is at least \(3n/4-4h-R\) in the bipartite case and at least
\(n-1-h-2R\) in the general case. Both bounds exceed \(n/2\).
For nonadjacent exposed vertices \(x,y\), the mates of the neighbors
of \(x\) and the neighbors of \(y\) must intersect. Both sets lie in a
common universe of size at most \(n\). Such an intersection yields an
augmenting path of length three. Adjacent exposed vertices need only
one edge. Thus each residual graph before the further deletions
satisfies \(\Aug_3\). Apply \Thm{thm:core} and combine the answers
over the preliminary choices as in~\eqref{eq:branches}.
\end{proof}

\begin{proof}[Proof of \Thm{thm:ore}]
It remains to handle a pair \(P,Q\) satisfying~\eqref{eq:pair}.
Put \(a=|P|\), \(b=|Q|\). Whenever we fix matching edges, we enumerate
every eligible choice and delete its endpoints. For disjoint residual
pieces \(H_1,H_2\), combine the answers by taking
\[
    \{\,w(J)+s_1+s_2 : s_1\in\spec(H_1),\ s_2\in\spec(H_2)\,\}
\]
for the fixed matching \(J\), with the analogous rule for one piece.
The witnesses are unions of the three matchings. Take the union over
all choices of \(J\).

\step{Bipartite graphs}
If \(a+b>n\), then \(P\) has fewer than \(a\) possible partners.
Otherwise every perfect matching uses exactly \(n-a-b\le D\) edges
in \((X\setminus P)\times(Y\setminus Q)\). Fix these edges and discard
the other edges in that rectangle. The remaining parts have class
sizes \(a,a\) and \(b,b\), with \(P\) and \(Q\) on their respective
sides.

For \(x\in P\), choose any \(y\in Q\). Since
\(\deg_G(y)\le n-a\), we have \(\deg_G(x)\ge a-c\). Thus \(x\) has
at most \(n-b-a+c\le D+c\) nonneighbors in \(Y\setminus Q\).
The same bound holds for vertices of \(Q\) on the other side.
Deleting vertices only decreases these numbers. Apply \Lem{lem:dense}
to both parts.

\step{General graphs with disjoint sets}
Fix the matching edges meeting the at most \(D\) vertices outside
\(P\cup Q\). There are no edges between the remaining parts of \(P\)
and \(Q\). For \(x\in P\), any \(y\in Q\) has
\(\deg_G(y)\le n-a-1\), so \(\deg_G(x)\ge a+1-c\).
At most \(D\) of its neighbors lie outside \(P\). It therefore has
at most \(D+c\) nonneighbors other than itself in \(P\). Interchanging
the sets gives the other bound required by \Lem{lem:dense}.

\step{General graphs with overlapping sets}
Write \(I=P\cap Q\) and \(i=|I|>0\). Every vertex in \(I\) has all its
neighbors outside \(P\cup Q\), so \(I\) is independent and these degrees
are at most \(n-a-b+i\le D+i\).

If \(I=\{v\}\), fix the matching edges meeting
\(\{v\}\cup N_G(v)\), a set of size at most \(D+2\).
Every remaining vertex was nonadjacent to \(v\) and hence had degree
at least \(n-c-D-1\) in \(G\). Apply \Lem{lem:dense} with \(h=c+D\).

If \(i\ge 2\), two distinct vertices of \(I\) give
\(2(D+i)\ge n-c\). When \(i>n/2\) no perfect matching exists.
Otherwise a perfect matching uses exactly \(n/2-i\le D+c/2\) edges
with both endpoints outside \(I\). Fix these edges and remove all
other edges internal to \(V(G)\setminus I\). This leaves a balanced
bipartite graph with one class \(I\). For any \(x\in I\), a second
vertex in \(I\) has degree at most \(n-i\), so \(\deg_G(x)\ge i-c\).
Thus \(x\) has at most \(n-2i+c\le 2D+2c\) nonneighbors outside \(I\).
Apply \Lem{lem:dense} once more.

Each case fixes \(O(c+1)\) edges and leaves at most two instances of
\Lem{lem:dense} with \(h=O(c+1)\). Together with the search for \(P,Q\),
this gives the claimed bound.
\end{proof}

\subsection{A limit of minimum-degree assumptions}\label{sec:padding}

\begin{proposition}\label{prop:padding}
For each fixed \(0<\eta<1\), there is a polynomial-time transformation
from an arbitrary instance \(H\) to an instance \(G\) satisfying
\[
         \delta(G)\ge n/2-n^\eta,\qquad \spec(G)=\spec(H).
\]
This holds separately for general and for balanced bipartite graphs.
\end{proposition}

\begin{proof}
Let \(s\ge 1\) be the size of \(H\) in the appropriate convention,
and set \(t=s^{\lceil1/\eta\rceil}\).
In the bipartite case split each class into groups of sizes \(t,s,t\).
Use the following block pattern, where \(B_{u,v}\) denotes a complete
blue bipartite graph with class sizes \(u,v\).
\[
 \begin{array}{c|ccc}
       & t & s & t\\ \hline
   t   & B_{t,t} & B_{t,s} & B_{t,t}\\
   s   & \varnothing & H & B_{s,t}\\
   t   & \varnothing & \varnothing & B_{t,t}
 \end{array}
\]
The first right group must use the entire first left group, and the
last left group must use the entire last right group. This forces a
perfect matching in the middle block, and any such matching extends.

For a general graph, add an independent set \(I\) and a clique \(J\),
each of size \(t\). Join \(J\) completely to \(I\) and to \(H\),
and color all new edges blue. Covering \(I\) uses all of \(J\),
leaving exactly \(H\). Again every perfect matching of \(H\) extends
without changing the red count.

In either construction \(n=2t+s\) and
\(\delta(G)\ge t=n/2-s/2\ge n/2-n^\eta\).
The size is polynomial in \(s\) for fixed \(\eta\).
\end{proof}

The reduction uses edges that cannot occur in any perfect matching.
It leaves open the effect of requiring every edge to occur in some
perfect matching.

\section{A test for random and pseudorandom graphs}\label{sec:random}

Choose \(j=\lfloor4/\alpha\rfloor+1\) and put \(r=4j+1\), with \(R\)
as in~\eqref{eq:parameters}. Let \(A\) be the adjacency matrix of a
general graph or the biadjacency matrix of a balanced bipartite graph.
In either case \(A\) is \(n\times n\). Let \(J\) be the all-ones
matrix, \(\rho=n^{-2}\sum_{u,v} A_{uv}\), and \(\|\cdot\|\) the
Euclidean operator norm. Define
\[
       b=\lfloor n^{1/j}\rfloor,\qquad
       T=\lceil 2n/b\rceil,\qquad f=\lfloor b/512\rfloor .
\]
The test requires
\begin{align}
   b&\ge4096(R+1),\qquad T\le n,\qquad f^{2j}\ge T,
                                                    \label{eq:size}\\
   \rho&>0,\qquad \delta(G)\ge \rho n/2,\qquad
             \|A-\rho J\|\le \rho n/b.              \label{eq:mix}
\end{align}
All size conditions hold for sufficiently large \(n\) at fixed \(j\),
since \(f^{2j}=\Theta_j(n^2)\). The inequalities can be tested using
exact arithmetic. Compute \(b\) by integer comparisons and check
positive semidefiniteness of the rational matrix
\[
       (\rho n/b)^2 I-(A-\rho J)^\top(A-\rho J).
\]
Clear denominators and eliminate on positive diagonal pivots. Reject
a negative diagonal entry or a zero diagonal entry with a nonzero row.
Each Schur complement entry is a bordered minor divided by the principal
minor on the pivots. Hadamard's inequality thus gives polynomial bit
lengths when fractions are reduced.

\subsection{Growing two disjoint alternating trees}

\begin{lemma}\label{lem:spectral}
Conditions~\eqref{eq:size} and~\eqref{eq:mix} imply \(\Aug_r\).
\end{lemma}

\begin{proof}
First consider a set \(S\) of \(s\) vertices, \(1\le s\le T\), restricted
to one class in the bipartite case. Transpose \(A\) if necessary and
put \(z=A^\top\mathbf 1_S\). The support of \(z\) is the union \(N(S)\)
of the neighborhoods in the original graph. By~\eqref{eq:mix},
\[
       \|z\|_1\ge \rho ns/2,\qquad
       \|z\|_2^2\le 2\rho^2 ns^2+2(\rho n/b)^2s .
\]
Since \(b\le n\), we have \(T\le 2n/b+1\le3n/b\). Cauchy--Schwarz gives
\begin{equation}\label{eq:neighborhood}
 |N(S)|\ge\frac{\|z\|_1^2}{\|z\|_2^2}
   \ge\frac{1}{8(1/n+1/(b^2s))}
   \ge\frac{1}{16}\min\{n,b^2s\}\ge\frac{bs}{48}.
\end{equation}
Also, any two disjoint sets of size \(T\), one per class in the
bipartite case, have an edge between them. Indeed, their indicator
vectors give a lower bound of
\(\rho T^2-(\rho n/b)T>0\) on the number of such edges.

Now delete at most \(R\) pairs and let \(M\) expose exactly \(x,y\).
Grow two vertex-disjoint trees rooted at \(x\) and \(y\). In each tree
the current frontier consists of vertices at even distance from its
root, initially just the root. Every other vertex already used belongs
to a matching edge whose two endpoints lie in the same tree.
At the start of a round the two frontiers have the same size \(s<T\).
From each frontier we select
\[
                       h=\min\{T,fs\}
\]
distinct unused edges of \(M\), each with an endpoint adjacent to a
frontier vertex. Attach that endpoint to one such parent, and then
attach its mate. The mates form the new frontier.

To justify the choice, every completed round before reaching \(T\)
at least doubled the frontier. Thus the two trees together use at most
\(8s\) vertices at the start of the round. When extending the second
tree, the first has used \(2h\) additional vertices. Even after
discarding these, the previously used vertices and the deleted vertices,
\eqref{eq:neighborhood} leaves at least
\[
            bs/48-2R-8s-2h\ \ge\ 2h
\]
neighbors. Here \(4h\le bs/128\) and
\(2R+8s\le 8(R+1)s\le bs/512\).
Each remaining neighbor is matched, and its mate is unused as well.
Each matching edge accounts for at most two neighbors, so at least
\(h\) distinct edges are available. Choosing a single parent for each
edge keeps the two trees disjoint and acyclic.

Within \(2j\) rounds both frontiers have size \(T\). They are in
opposite classes in the bipartite case. An edge joining them is
outside \(M\), since every used matching edge lies within one tree.
The two root paths and the joining edge give a simple augmenting path
of length at most \(4j+1+4j=2r-1\).
\end{proof}

\subsection{Probability of passing the test}

\begin{proof}[Proof of \Thm{thm:random}]
We show that a random host satisfies all three
conditions in~\eqref{eq:mix} with high probability. Set \(Z=A-\E A\). For some constant \(C_j\)
depending only on \(j\),
\begin{equation}\label{eq:trace}
              \E\tr\bigl((ZZ^\top)^j\bigr)\le C_j n(np)^j .
\end{equation}
To see this, expand the trace as a sum over closed walks of length
\(2j\) alternating between row and column indices. For a general graph,
identify equal row and column labels, count both orientations of an
edge as the same random variable, and omit terms using a diagonal
entry. For a bipartite graph keep the two index classes separate.

Centering and independence make the expectation zero for any walk
using an edge exactly once. A remaining walk uses \(e\le j\) distinct
edges and at most \(e+1\) distinct vertices, since it is connected.
There are only \(O_j(1)\) patterns of equalities among the indices
and \(O_j(n^{e+1})\) labelings for each such pattern. The absolute
value of each centered entry is at most one, and its second moment
is \(p(1-p)\le p\). Consequently the expectation of a product has
absolute value at most \(p^e\). Summing and using \(np\ge 1\)
proves~\eqref{eq:trace}.

Since \(\|Z\|^{2j}\le\tr((ZZ^\top)^j)\), Markov's inequality gives
\[
           \Pr\bigl(\|Z\|>n^{1/j}\sqrt{np}\bigr)\le C_j/n .
\]
The expectation of \(A\) is \(p(J-I)\) in the general case and \(pJ\)
in the bipartite case. Testing \(A-pJ\) against the normalized
all-ones vector on both sides gives \(n|\rho-p|\le\|A-pJ\|\).
Outside the exceptional event,
\[
  \|A-\rho J\|\le 2\|A-pJ\|
       \le 2\bigl(n^{1/j}\sqrt{np}+p\bigr)=o(np/b).
\]
Indeed, \(b\le n^{1/j}\), \(np\ge n^\alpha\) and
\(2/j<\alpha/2\). The same bound on \(\|A-pJ\|\) gives
\(\rho=(1+o(1))p\), proving the norm inequality in~\eqref{eq:mix}.

Each degree has mean \((n-1)p\) or \(np\). A Chernoff bound and a union
bound over at most \(2n\) vertices give
\[
         \Pr\bigl(\delta(G)<2np/3\bigr)
           \le 2n\exp(-\Omega(np))=o(1).
\]
On the intersection of the two high-probability events,
\(\delta(G)\ge\rho n/2\) for sufficiently large \(n\).
Now \Lem{lem:spectral} and \Thm{thm:core} give the algorithm, since
\(r=4j+1=O(\alpha^{-1})\). Both the test and the augmenting-path
guarantee are independent of all edge colors.
\end{proof}

\section{An exact answer or an empty pair in bipartite graphs}\label{sec:cut}

The proof for high degree used a search for an obstruction before
running the algorithm. For arbitrary bipartite graphs we can instead
extract an obstruction from a failed augmentation. The difficulty is
that \Lem{lem:congruence} used the short-path promise for every perfect
matching, including those that the algorithm never constructs.

\begin{mainthm}[Bipartite alternative]\label{thm:cut}
Let \(G=(X,Y;E)\) be a balanced bipartite graph with \(n\ge 2\), and let
\(h\ge 1\) be an integer. Put
\[
 r=2h+1,\qquad \gamma=n^{1/h},\qquad R=2(2r+1)(2r)^3.
\]
In time \(n^{O(h^4)}\), a deterministic algorithm returns either
\(\spec(G)\) with witnesses or nonempty sets \(P\subseteq X\),
\(Q\subseteq Y\) satisfying
\begin{equation}\label{eq:cut}
 E(P,Q)=\varnothing,\qquad
 n-|P|-|Q| < R+(\gamma-1)\min\{|P|,|Q|\}.
\end{equation}
In particular, if no such sets exist, the algorithm computes \(\spec(G)\).
\end{mainthm}

The second output need not imply infeasibility. Whenever a perfect
matching exists, \(n-|P|-|Q|\) counts exactly how many of its edges
lie in \((X\setminus P)\times(Y\setminus Q)\).
Unlike the bound \(D\) in \Sec{sec:degree}, the right side
of~\eqref{eq:cut} can grow with \(n\) even for fixed \(h\).

\subsection{The rank expression for an empty pair}\label{sec:slack}

For \(F\subseteq E\) let \(r_X(F)\) and \(r_Y(F)\) count the distinct
left and right endpoints in \(F\), respectively. These are the ranks
of the two partition matroids on \(E\), represented by assigning to
each edge the unit column of its endpoint in the corresponding class.
For an ordered partition \(E=U\mathbin{\dot\cup}V\), put
\begin{equation}\label{eq:slack}
 p=n-r_X(V),\qquad q=n-r_Y(U),\qquad
 d(U,V)=r_X(V)+r_Y(U)-n=n-p-q .
\end{equation}
If a perfect matching \(M\) exists, then
\[
 d(U,V)=\bigl(r_X(V)-|M\cap V|\bigr)
          +\bigl(r_Y(U)-|M\cap U|\bigr)\ge0.
\]
The order matters because reversing \(U,V\) can change the two ranks.

Take \(P\) to be the left vertices missed by \(V\), and \(Q\) the
right vertices missed by \(U\). Then \(|P|=p\), \(|Q|=q\) and
\(E(P,Q)=\varnothing\). Conversely, given an empty pair \(P,Q\),
put all edges meeting \(P\) in \(U\) and the rest in \(V\).
Then \(p\ge|P|\) and \(q\ge|Q|\). It follows that the absence of
a pair satisfying~\eqref{eq:cut} is equivalent to
\[
         d(U,V)\ge R+(\gamma-1)\min\{p,q\}
         \quad\text{whenever } p,q\ge1 .
\]
In particular, the bipartite split in \Sec{sec:pieces} has
\(d(U,V)=|N(P)|-|P|\le D\) when a perfect matching exists.
Indeed, all left vertices outside \(P\) then meet \(V\).

\subsection{Rank growth in an exchange graph}\label{sec:growth}

We give the argument for two linear matroids. This separates the
augmentation step, which uses ranks, from the later step of controlling
red counts. For two linear matroids of rank \(N\ge1\) on the same set
\(E\), let \(r_1,r_2\) be their rank functions. For \(E=U\mathbin{\dot\cup}V\)
write \(p=N-r_1(V)\), \(q=N-r_2(U)\) and \(d=N-p-q\).

Let \(I\) be a common independent set of size \(N-1\). Use the standard
exchange graph for matroid intersection~\cite{Cunningham}.
An element \(e\notin I\) is a source if \(I+e\) is independent in the
first matroid, and a sink if it is independent in the second. For
\(i\in I\), \(e\notin I\), put an arc \(i\to e\) if \(I-i+e\) is
independent in the first matroid and an arc \(e\to i\) if it is
independent in the second. Here \(+\) and \(-\) denote insertion and
deletion of single elements.

\begin{lemma}\label{lem:growth}
Let \(h\ge1\) be an integer and \(\gamma>1\) with \(\gamma^h\ge N\).
From the representations and \(I\) one can find either
\begin{enumerate}[label=\textup{(\roman*)}]
\item a shortest source-to-sink path containing at most \(4h+1\)
elements, whose symmetric difference with \(I\) gives a common basis, or
\item an ordered partition with \(p,q\ge1\) and
\(d<(\gamma-1)\min\{p,q\}\).
\end{enumerate}
\end{lemma}

\begin{proof}
First consider a shortest path \(e_0,i_1,e_1,\ldots,i_s,e_s\).
In the first representation, each \(e_j\) with \(j\ge1\) is in the
span of \(I\), since otherwise it would be a later source. Its
coordinate at \(i_j\) is nonzero, and its coordinates at \(i_k\) for
\(k<j\) vanish. A nonzero earlier coordinate would give a shortcut.
The resulting triangular submatrix is nonsingular, so replacing
\(i_1,\ldots,i_s\) by \(e_1,\ldots,e_s\) preserves the span and
independence. We may then add \(e_0\). The reverse path gives the same
argument for the second representation, adding \(e_s\) last. This also
covers \(s=0\).

Suppose now that no sink lies within \(4h\) arcs of the sources.
For \(j\ge 0\), let \(X_j\) be the elements of \(I\) within \(2j-1\)
arcs of a source, with \(X_0=\varnothing\). Define
\[
    V_j=\cl_1(I\setminus X_j),\qquad U_j=E\setminus V_j,
\]
where \(\cl_1(F)\) consists of all elements whose first columns lie
in the span of \(F\). Then \(U_j\) consists of \(X_j\) and exactly
the outside elements at distance at most \(2j\). Indeed, an outside
element belongs to \(U_j\) precisely when it is a source or its
coordinates on \(I\) include a nonzero entry in \(X_j\).

For \(0\le j\le 2h\), no outside element of \(U_j\) is a sink. In the
second representation it is spanned by \(X_{j+1}\), since every nonzero
coordinate gives an arc to an element at distance at most \(2j+1\).
As \(X_j\subseteq X_{j+1}\), the entire set \(U_j\) is spanned by
\(X_{j+1}\) there. Writing \(p_j,q_j,d_j\) for the parameters of this
partition gives
\[
        p_j=1+|X_j|,\qquad q_j\ge N-|X_{j+1}|\ge 1.
\]
In particular, \(p_{j+1}+q_j\ge N+1\). Hence, when the indices lie
between \(0\) and \(2h\),
\begin{equation}\label{eq:growth}
 p_{j+1}\ge p_j+d_j+1,\qquad
 q_{j-1}\ge q_j+d_j+1 .
\end{equation}

Assume that \(d_j\ge(\gamma-1)\min\{p_j,q_j\}\) for all \(2h+1\)
indices. At each index with \(p_j\le q_j\), the first inequality
in~\eqref{eq:growth} increases \(p\) by a factor strictly larger
than \(\gamma\) in the forward direction, except possibly at \(j=2h\).
At every other index the second inequality does the same for \(q\)
in the backward direction, except possibly at \(j=0\).
One direction has at least \(h+1\) indices, so at least \(h\) increases
are available. The sets \(X_j,U_j\) are nested, making \(p\)
nondecreasing forward and \(q\) nondecreasing backward.
Starting at a value at least one, that parameter must exceed
\(\gamma^h\ge N\), a contradiction. A breadth-first search and rank
computations on the resulting layers find the required partition.
\end{proof}

\subsection{Checking the congruence without a promise}\label{sec:walk}

For a set \(A\) of integers, let \(\mon{A}\) be the set of all finite
sums of elements of \(A\), allowing repetitions and the empty sum.
We use the following procedure both to check \Lem{lem:congruence} and
to handle uniform vertex blow-ups in \App{app:clones}.

\begin{lemma}\label{lem:generators}
Let \(M\) be a minimum-weight perfect matching in a balanced bipartite
graph \(H\), and set \(A=\spec(H)-w(M)\). In deterministic polynomial
time one can find \(W\subseteq A\), with a witness for each member,
such that \(\mon W=\mon A\).
\end{lemma}

\begin{proof}
Let \(m\) be the size of each class. Identify each right vertex \(M(j)\)
with its left mate \(j\). Each edge \(iM(j)\) defines an arc \(i\to j\)
of gain
\[
             c(i,j)=w(iM(j))-w(iM(i)).
\]
A directed simple cycle replaces the matching edges of its vertices
by their cyclic reassignment. Its gain is therefore nonnegative and
belongs to \(A\). Loops have gain zero. Conversely, comparing \(M\)
with any perfect matching gives a permutation of the left vertices.
Its cycle decomposition writes the difference in weights as a sum of
simple cycle gains.

For every starting vertex, use a dynamic program whose state records
the length, last vertex and total gain of a walk. Start with length
and gain zero, and extend by each outgoing arc, adding its gain.
For lengths up to \(m\), the gain lies in \([-m,m]\), so the state
space is polynomial. Store one predecessor per reachable state.
For each gain of a closed walk of length between \(1\) and \(m\),
recover one such walk and split it at repeated vertices into simple
cycles. Put the individual cycle gains into \(W\), retaining their
single-cycle witnesses, and include \(0\) with witness \(M\).

Every simple cycle has length at most \(m\). Even if the walk retained
for its gain is different, the recovered cycles express the same gain
as a sum of members of \(W\). Thus \(A\subseteq\mon W\), whereas
\(W\subseteq A\) by construction. This proves the claim.
\end{proof}

\begin{proof}[Proof of \Thm{thm:cut}]
Run the algorithm of \Sec{sec:recursive} with \(r=2h+1\).
Check the congruence in each feasible call as described below. For every
augmentation, run a breadth-first search from the exposed left vertex,
orienting matching edges right to left and all other edges left to right.
If no path of length at most \(4h+1\) reaches the exposed right vertex,
return a pair for the original graph and stop the entire recursion.

\step{Extracting a pair}
Suppose a near-perfect matching has no augmenting path of length at
most \(4h+1\) after \(\tau\le R\) pair deletions, including temporary
ones. Work in this induced graph of class size \(N=n-\tau\ge1\).
An isolated vertex and the opposite residual class satisfy~\eqref{eq:cut}
since \(n-|P|-|Q|=\tau-1<R\).

Otherwise both endpoint matroids have rank \(N\). A shortest
source-to-sink path in the exchange graph gives a simple augmenting
path with one edge per element. Indeed, each outside element after
the first is a nonsource and shares its left endpoint with the preceding
matching edge. Each outside element before the last is a nonsink and
shares its right endpoint with the next matching edge. No matching
edge repeats.

Thus \Lem{lem:growth} with \(\gamma^h=n\ge N\) gives a partition.
Take \(P,Q\) as in \Sec{sec:slack}. The graph is induced, so
\(E_G(P,Q)=\varnothing\), and with \(a=\min\{p,q\}>0\),
\[
    n-|P|-|Q|=\tau+d<\tau+(\gamma-1)a\le R+(\gamma-1)a.
\]
To test \(d<(\gamma-1)a\), accept if \(a+d<0\) and otherwise
compare \((a+d)^h<na^h\).

\step{Checking the congruence}
Given a minimum-weight perfect matching \(M\) of \(H\), compute \(W\) by
\Lem{lem:generators}. If \(S=\gains(H)\) is empty, test
\(W\subseteq\{0\}\). Otherwise test \(W\subseteq(\gcd S)\Z\).
As the right side is closed under addition, a pass proves the same
inclusion for \(\spec(H)-w(M)\), justifying \Lem{lem:congruence}.

On failure, take a violating witness \(M'\) from \Lem{lem:generators}
and attempt the sequence of \Lem{lem:sequence} from \(M\) to \(M'\).
If every repair succeeded, the signed-sum argument of
\Lem{lem:congruence} would contradict the violation. A failed search
therefore yields a pair as above.

\step{Certifying the extrema}
When all cycles have been selected, run both repairs
for~\eqref{eq:extrema} before optimizing on \(K=H-U\). If a search
fails, extract the pair \emph{before} restoring the temporarily deleted
vertices. The current matching then exposes one vertex per class, and
\(\tau\le 2LB+t+(j-1)\le R\). This also handles the case in which
\(K\) has no perfect matching. If both repairs finish, the two resulting
matchings certify~\eqref{eq:extrema}. Together the repairs use at most
\(2t\le2B\) breadth-first searches per call.

The remaining searches construct the sequence on \(K\). If none
fails, the proof of \Thm{thm:core} applies. The extra work per call
is polynomial apart from the attempted sequence of cost \(n^{O(r)}\).
With \(r=2h+1\) the total time is \(n^{O(h^4)}\).
\end{proof}

\section{Discussion and open questions}\label{sec:discussion}

Can the running time in \Thm{thm:ore} be reduced to
\(f(c)n^{O(1)}\)? The degree sum bounds both the number of edges
guessed in a split and the number of missing neighbors in the resulting
pieces. Both currently contribute to the exponent.

In \Thm{thm:cut} the split may be unbalanced and the number of edges
to guess may grow with \(n\). Can one combine the counts of the two
parts without guessing all the endpoints? \App{app:clones} shows how
additive information suffices for uniform blow-ups. \App{app:examples}
shows a limitation of insisting that every exchange preserve the red
count. Even when every edge occurs in a target solution, the graph of
solutions under small exchanges can be disconnected while \(d(U,V)\)
and \(d(V,U)\) are large for every balanced partition.

\clearpage
\appendix
\section{Uniform blow-ups of bipartite graphs}\label{app:clones}

For a balanced bipartite graph \(H\) and a positive integer \(b\), form
\(H^{(b)}\) by replacing every vertex with \(b\) copies and every edge
with a complete bipartite graph of the same color between its two
groups of copies. For a finite set \(A\) of integers, let \(bA\) denote
the sums of exactly \(b\) elements of \(A\), allowing repetitions.

\begin{proposition}\label{prop:clones}
For \(A=\spec(H)\) we have \(\spec(H^{(b)})=bA\).
If \(A\ne\varnothing\), put \(D=\max A-\min A\). For
\(b\ge\max\{1,D-2\}\), given \(H\) and \(b\) one can compute
\(\spec(H^{(b)})\) with witnesses deterministically in polynomial time
in the explicit size of \(H^{(b)}\), without first computing \(A\).
\end{proposition}

\begin{proof}
Project a perfect matching of \(H^{(b)}\) to the original vertices.
The result is a \(b\)-regular bipartite multigraph supported on \(H\).
By Hall's theorem it has a perfect matching, whose removal leaves a
\((b-1)\)-regular bipartite multigraph. Iterating gives \(b\) perfect
matchings of \(H\) with the same total weight. Conversely, place the
\(j\)-th of any \(b\) perfect matchings on the \(j\)-th copies of the
vertices. This proves the identity, including the case \(A=\varnothing\).

\step{Finding generators at both ends}
Ordinary weighted matching handles the empty case and gives
\(\ell=\min A\) and \(D=\max A-\ell\) otherwise. If \(D=0\), repeat
a single witness \(b\) times. Assume \(D>0\) and write \(X=A-\ell\).
By \Lem{lem:generators}, applied first to red weights and then to blue
weights, we find a set \(W\) with witnesses such that
\begin{equation}\label{eq:monoids}
   \{0,D\}\subseteq W\subseteq X,\qquad
   \mon W=\mon X,\qquad \mon{D-W}=\mon{D-X}.
\end{equation}
Indeed, a gain \(u\) relative to a minimum-blue matching is a loss
of \(u\) relative to a maximum-red matching. Include \(D-u\) in \(W\)
for each such generator, together with the red generators and the two
extremes. All these elements lie in \(X\).

\step{Bounding the number of summands}
Set \(g=\gcd W=\gcd X\), where equality follows from~\eqref{eq:monoids},
and let \(Y=W/g\), \(Z=X/g\), \(d=D/g\), with division elementwise.
We claim \(bY=bZ\) in the stated range. For \(|Y|\ge4\), the sumset
theorem of Granville and Walker~\cite[Theorem~1]{GW} applies, since
\(\min Y=0\), \(\max Y=d\), \(\gcd Y=1\) and
\(b\ge D-2\ge d-|Y|+2\). It gives
\[
 bY=\{z\in\Z:0\le z\le bd,\ z\in\mon Y,\ bd-z\in\mon{d-Y}\}.
\]
Every element of \(bZ\) meets these two membership conditions by
\eqref{eq:monoids} after division by \(g\). The reverse inclusion
\(bY\subseteq bZ\) follows from \(Y\subseteq Z\).

If \(|Y|=2\), the gcd condition forces \(d=1\) and \(Y=Z\).
If \(Y=\{0,a,d\}\) and \(z\in Z\) lies strictly between \(0\) and \(d\),
then \(z\in\mon Y\) gives \(z\ge a\), while
\(d-z\in\mon{d-Y}\) gives \(d-z\ge d-a\). Hence \(z=a\), again
giving \(Y=Z\).

It follows that \(bA=b\ell+bW\). Compute the sets \(iW\) for
\(0\le i\le b\) by starting from \(\{0\}\) and adding one member
of \(W\) at a time. All sums lie in \([0,bD]\). Keeping predecessors
recovers \(b\) witnesses to place on the copies for each output weight.
\end{proof}

\begin{example}[Sharpness of the membership test]\label{ex:tight}
The extremal set \(\{0,1,D-1,D\}\) in the sumset theorem~\cite{GW}
is realizable by bipartite perfect matchings. For \(D\ge4\), start with
vertices \(0,\ldots,D-1\), a blue loop at each, the red directed cycle
\(0\to1\to\cdots\to D-1\to0\), a red arc \(0\to2\), and a blue arc
\(1\to0\). Split each vertex into a left and a right copy, replacing
an arc \(u\to v\) by the edge from the left copy of \(u\) to the
right copy of \(v\). Perfect matchings correspond to directed cycle
covers. All nonloop simple cycles pass through \(0\), and their
red counts are \(1,D-1,D\), so \(A=\{0,1,D-1,D\}\).

Both \(\mon A\) and \(\mon{D-A}\) contain every nonnegative integer,
yet \(D-2\notin (D-3)A\). Only zeros and ones can occur in a sum of
that size, and \(D-3\) ones do not suffice. This example concerns the
threshold for the two membership tests. It gives no computational
lower bound for smaller blow-ups.
\end{example}

\section{Limits of local exchange information}\label{app:examples}

Call a partition \(E=U\mathbin{\dot\cup}V\) \emph{balanced} if
\(|U|,|V|\ge |E|/3\). We use \(d(U,V)=r_1(V)+r_2(U)-N\)
from \Sec{sec:growth}, with \(N=n\) and endpoint ranks in the
bipartite example. The first example concerns exchanges that preserve
the red count. The second concerns the information available from all
single-element exchanges at one common basis.

\subsection{Separated matchings of the same weight}\label{app:petals}

\begin{proposition}\label{prop:petals}
For every positive multiple \(s\) of four there is a balanced bipartite
graph and a target \(k\) such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every edge occurs in a perfect matching of weight \(k\).
\item The graph on perfect matchings of weight \(k\), with two adjacent
when a move between them introduces at most \(2s\) new red edges,
has at least \(2^{s/4}\) connected components.
\item Every balanced edge partition satisfies
\(\min\{d(U,V),d(V,U)\}\ge4s\).
\end{enumerate}
\end{proposition}

\begin{proof}
Take \(s\) directed cycles sharing a single common vertex and otherwise
vertex-disjoint, with lengths
\(\ell_i=2s+2i+1\) for \(0\le i<s\). Color their arcs red and add a
blue loop at each vertex. There are
\(n_0=1+\sum_i(\ell_i-1)=3s^2-s+1\) vertices. Split them into left
and right copies as in Example~\ref{ex:tight}, and then take the
uniform blow-up with \(b=4s\).

Project a perfect matching to multiplicities on the original arcs.
Each vertex has indegree and outdegree \(b\) counting multiplicity.
At every vertex other than the common one, the loop contributes equally
to both degrees. Thus each arc of cycle \(i\) has a common multiplicity
\(q_i\). Conversely every choice of integers \(q_i\ge0\) with
\(\sum_i q_i\le b\) occurs. Fill the remaining degrees with loops,
then assign distinct left copies to outgoing incidences and distinct
right copies to incoming incidences. The total red count is
\(\sum_i\ell_i q_i\).

Set \(k=3s^2=\sum_i\ell_i\). Taking every \(q_i=1\) leaves positive
multiplicity on all loops. Permuting the left and right copies
independently places any given edge in a matching of weight \(k\).
In each consecutive block of four coordinates, replacing
\((1,1,1,1)\) by \((2,0,0,2)\) preserves both the sum and the
weighted sum, since the lengths form an arithmetic progression.
This gives \(2^{s/4}\) distinct vectors. A move to any different vector
of the same weight must increase some coordinate \(q_i\). It then
introduces a new red edge above each of the \(\ell_i\ge2s+1\) arcs
of that cycle. Hence every allowed move preserves the vector.
The move relation is symmetric because the two matchings have equal
red counts.

For the rank bound, write \(m=|E|\). Give corresponding left and right
copies the same label and let \(S\) be the labels whose left vertices
have all incident edges in \(U\). Let \(T\) be the labels of right
vertices incident to \(U\). The loop edges imply \(S\subseteq T\),
and~\eqref{eq:slack} gives
\[
                    d(U,V)=|T\setminus S|.
\]
If \(S\) is empty, count edges of \(U\) by right endpoints. If \(T\)
is the full label set, count edges of \(V\) by left endpoints.
In either case the maximum degree is at most \((s+1)b\), so
\[
          |T\setminus S|\ge \frac{m}{3(s+1)b}
                  \ge\frac{n_0 b}{3(s+1)}\ge b.
\]
Here the loop blocks alone give \(m\ge n_0b^2\).

Otherwise suppose \(|T\setminus S|<b\) and identify left and right
vertices with the same label, directing edges from left to right.
After deleting \(T\setminus S\) at least one copy of each original
vertex remains. The resulting digraph is strongly connected, since the
original directed cycles meet at their common vertex and every arc
lifts to all pairs of copies. Yet no arc goes from the nonempty set
\(S\) to the nonempty complement of \(T\). This contradicts strong
connectivity. Interchanging \(U,V\) proves the other rank bound.
\end{proof}

Any rooted binary tree whose leaves are the edges has a balanced
partition induced by a tree edge. Descend to a child with more than
\(2m/3\) leaves as long as possible. At the stopping vertex the larger
child has between \(m/3\) and \(2m/3\) leaves. Thus the bound also
applies to some cut in every such decomposition. Nevertheless, the
graph before the uniform blow-up has attainable counts
\(0,\ell_0,\ldots,\ell_{s-1}\), with range \(D=4s-1\).
Proposition~\ref{prop:clones} therefore solves the constructed family.

\subsection{Identical single exchanges and different attainable counts}

\begin{proposition}\label{prop:signs}
For \(n\ge6\) with \(n\equiv2\pmod 4\), there are two instances of
intersection of rank-\(n\) linear matroids over \(\mathbb Q\) with
the same all-blue common basis. The two representations of each
matroid agree entrywise in absolute value, and all single exchanges
at that basis agree. Exactly one instance has a common basis with
\(n/2\) red elements. In both instances every balanced partition
satisfies
\(\min\{d(U,V),d(V,U)\}\ge\lfloor n/6\rfloor-1\).
\end{proposition}

\begin{proof}
Order the elements as blue \(e_1,\ldots,e_n\) followed by red
\(f_1,\ldots,f_n\). Represent the first matroid by \([I\ I]\) and
the second by \([I\ C]\), where \(C\) is one of the two matrices
\[
 C^-_{ij}=
 \begin{cases}
    n^3\sgn(i-j)+1/(i-j) & i\ne j,\\
    0 & i=j,
 \end{cases}
 \qquad C^+_{ij}=|C^-_{ij}|.
\]
At the blue basis, exchanging \(e_i\) for \(f_j\) is possible in the
first matroid exactly when \(i=j\), and in the second exactly when
\(i\ne j\) for either matrix.

A basis of the first matroid selects one of \(e_i,f_i\) at each
index. If \(S\) indexes the red choices, this is a common basis
exactly when \(\det C[S,S]\ne0\). The matrix \(C^-\) is skew-symmetric,
so its odd-order principal minors vanish. For \(k=|S|\ge2\),
\(C^+[S,S]/n^3\) is \(J_k-I_k\) plus a symmetric error of operator
norm at most \((k-1)/n^3<1\), by the maximum absolute row sum.
The all-ones matrix \(J_k\) has eigenvalues \(k,0,\ldots,0\).
Thus \(J_k-I_k\) has least singular value one, and the perturbed
matrix is nonsingular. Taking \(k=n/2\), which is odd, separates the
answers.

For a balanced partition, let \(P,Q\subseteq\{1,\ldots,n\}\) index the
blue and red elements of \(U\), respectively. Put
\(a=|P\cap Q|\), \(t=|P\setminus Q|\) and
\(\bar P=\{1,\ldots,n\}\setminus P\).
Now \(r_1(V)=n-a\). Eliminating the unit columns indexed by \(P\)
gives \(r_2(U)=|P|+\rank C[\bar P,Q]\), so
\begin{equation}\label{eq:matrixcut}
             d(U,V)=t+\rank C[\bar P,Q].
\end{equation}
Set \(h=\lfloor\min\{|\bar P|,|Q|\}/2\rfloor\).
If \(h>0\), we can choose \(h\) rows in \(\bar P\) and \(h\) columns
in \(Q\) with all indices on one side strictly below those on the
other. Compare the \(h\)-th smallest elements of the two sets.
Take the first \(h\) indices of the set with the smaller value
(break ties arbitrarily) and the last \(h\) of the other.
Both sets have size at least \(2h\), so the separation is strict.

On this submatrix the sign of \(i-j\) is constant. Up to an overall
sign, either matrix restricts to a Cauchy matrix \((1/(i-j))\) plus
a constant matrix of rank one. The Cauchy matrix is nonsingular.
Indeed, if \(\sum_j x_j/(z-j)\) vanishes at all \(h\) selected row
indices, its numerator over the common denominator has degree at most
\(h-1\) and \(h\) roots. It vanishes identically, forcing each \(x_j=0\).
Thus the rank in~\eqref{eq:matrixcut} is at least \(h-1\), which also
holds for \(h=0\).

Finally \(2n/3\le |P|+|Q|\le4n/3\), so \(a\le2n/3\) and
\(|\bar P|=n-a-t\ge n/3-t\). Also
\(2|Q|+t\ge |P|+|Q|\ge2n/3\). Therefore
\[
 d(U,V)\ge t+h-1
    \ge t+\left\lfloor\frac{n/3-t}{2}\right\rfloor-1
    \ge \lfloor n/6\rfloor-1 .
\]
The same computation for the reversed partition finishes the proof.
\end{proof}

\section{Finite checks}\label{app:checks}

The following computations check individual steps of the proofs.
They do not constitute an implementation of the full recursive algorithm
or a formal verification of the theorems.

\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.33\linewidth}@{\hspace{.04\linewidth}}>{\raggedright\arraybackslash}p{.63\linewidth}@{}}
\toprule
Argument & Instances checked\\
\midrule
Cycle gains (\Lem{lem:window}) &
All \(1{,}359\) nonempty sets \(S\subseteq\{1,\ldots,L\}\) for
\(L=2,4,6,8,10\), using bounded subset sums.\\
Short paths (\Lem{lem:five}) &
All \(2^{13}\) choices of free edges for a fixed near-perfect
matching in each of \(K_6\) and \(K_{4,4}\).\\
Repaired sequences (\Sec{sec:core}) &
\(120\) dense graphs of order \(12\) and \(120\) dense bipartite
graphs of class size \(8\), with prescribed independent gains.\\
Sumsets (\App{app:clones}) &
All \(3^9=19{,}683\) absent, blue or red edge assignments on
\(3\times3\), and \(300\) planted \(6\times6\) instances.\\
Exchanges (Prop.~\ref{prop:petals}) &
Multiplicity vectors for \(s=4,8,12,16,20,24\).\\
Signs (Prop.~\ref{prop:signs}) &
Rational rank calculations for \(n=6,10,14,18,22\), exhaustive
for target subsets at \(n=6,10\) and balanced partitions at \(n=6\).\\
Rank growth (\Lem{lem:growth}) &
\(360\) instances over \(\mathbb F_2\) of ranks \(9,16,27,32\),
including examples with a long shortest augmenting path.\\
\bottomrule
\end{tabular}
\end{center}

\step{Augmenting paths}
Fix the two exposed vertices and all matching edges. For each choice of
the other edges we enumerated simple alternating paths up to length five.
When the exposed vertices were nonadjacent, the existence of such a path
agreed in every case with the test for an edge between the two sets of
mates in \Lem{lem:five}. The counts below are grouped by the shortest
augmenting path found. The final column includes all instances with no
augmenting path of length at most five.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Host & Length \(1\) & Length \(3\) & Length \(5\) & None up to \(5\)\\
\midrule
\(K_6\)     & \(4{,}096\) & \(2{,}800\) & \(446\) & \(850\)\\
\(K_{4,4}\) & \(4{,}096\) & \(2{,}368\) & \(480\) & \(1{,}248\)\\
\bottomrule
\end{tabular}
\end{center}

\step{Sequences and sums}
For the sequence tests, subset dynamic programming gave the two
extremal matchings. We checked the repaired steps with \(L=4\) and
tested coverage using four independent copies of each gain in
\(\{1,2,3,4\}\) or \(\{2,4\}\). These tests supply the gains directly
and omit the greedy cycle selection. For the blow-ups we enumerated
all perfect matchings of the original graph, then compared \(bW\)
with \(bX\) for \(\max\{1,D-2\}\le b\le D+2\) whenever a perfect
matching existed. This comparison covered \(15{,}632\) of the
\(3\times3\) instances and all \(300\) larger instances.

\step{Ranks}
The sign examples used rational elimination on the principal submatrices
and the submatrices in~\eqref{eq:matrixcut}. For the binary rank tests,
\(198\) instances gave a short augmentation, and we checked both ranks
after the exchange. In the other \(162\) instances we verified the
strict inequality of \Lem{lem:growth} at a breadth-first search layer
using integer powers with \(\gamma^h=N\).

\step{A failed repair in \Thm{thm:cut}}
Let \(r=3\). Take six disjoint 4-cycles with one red edge each
and a disjoint path \(K\) of 73 edges, alternately red and blue
starting with red. Join the path endpoints by blue edges to the two
ends of one of these red cycle edges, respecting the bipartition.
Only the six 4-cycles are short, so \(t=12\). We checked that
\(\ell=0\) but \(\ell'=37>rt=36\). Restricting an all-blue solution
leaves only the path endpoints exposed. The unique augmenting path
has length 73, so the search fails even though \(K\) has a perfect matching.

\clearpage
\phantomsection

\end{document}